\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{booktabs,tabularx,array,longtable}
\usepackage{float}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\usepackage{algorithm}
\usepackage{algpseudocode}

\hypersetup{
  pdftitle={Enumerating integers whose sum of divisors is a square},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\newcommand{\cN}{\mathcal{N}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\DeclareMathOperator{\sfp}{sf}
\DeclareMathOperator{\gpf}{P}
\newcommand{\xor}{\mathbin{\oplus}}

\title{Enumerating integers whose sum of divisors is a square}
\author{Mark Kim\\Independent Researcher\\\texttt{m7db@mail.ru}}
\date{December 4, 2026}

\begin{document}

\maketitle

\begin{abstract}
We study the problem of listing every integer $n\le X$ for which the sum of divisors $\sigma(n)$ is a perfect square. The standard method sieves $\sigma$ over the whole interval and costs time proportional to $X$, although the answer is a vanishing fraction of the interval. We write $n=ap^e$ with $p$ the largest prime factor of $n$ and use the fact that, when $p$ divides $n$ exactly, the condition on $n$ becomes $p+1=s\,t^2$, where $s$ is the squarefree part of $\sigma(a)$. This leaves a search over the cofactors $a$ only, organised as a tree. Three arithmetic facts keep the work small: the primes $p$ completing a large cofactor are read from a table indexed by $\sfp(p+1)$, a subtree is discarded when the squarefree part of $\sigma(a)$ is too large for any extension of $a$ to be a solution, and primality is decided with few bases. We prove that the procedure outputs every solution exactly once, that the tree has $O\bigl(X\exp(-\sqrt{\tfrac12\log X})\bigr)$ nodes, that the total running time is $O\bigl(X\exp(-\tfrac12\sqrt{\log X})\,(\log X+P(X))\bigr)$, where $P(X)$ is the cost of one deterministic primality test of an integer up to $X$ ($P(X)=O(\log X)$ for $X<2^{64}$ with the Miller--Rabin bases used here, and polylogarithmic in general), and, separately, that the node count is $X^{1-o(1)}$; hence the saving of the tree over $X$ is at least $\exp(\sqrt{\frac12\log X})$ and is $X^{o(1)}$, and its exact order is not determined. In the computed range the saving is much larger: the program counts the $1\,979\,846\,639$ solutions up to $10^{14}$ in 14 minutes on one core, and it is about $400$ times faster than a segmented sieve at $10^{10}$. We tabulate the counting function at every power of ten up to $10^{14}$. The same argument works when $\sigma$ is replaced by Euler's function $\varphi$ or when ``square'' is replaced by ``$k$-th power'', and we give counts for these variants.
\end{abstract}



\section{Introduction}\label{sec:intro}

Let $\sigma(n)=\sum_{d\mid n}d$. A positive integer $n$ is called a \emph{$\sigma$-square} if $\sigma(n)$ is the square of an integer. The first few are
\[
1,\ 3,\ 22,\ 66,\ 70,\ 81,\ 94,\ 115,\ 119,\ 170,\ 210,\ 214,\ \dots
\]
with $\sigma$-values $1,4,36,144,144,121,144,144,144,324,576,324$. We do not study the size or the density of this set. Our question is computational:

\begin{quote}
\emph{Given $X$, list all $\sigma$-squares $n\le X$, or at least count them, faster than by evaluating $\sigma(n)$ for every $n\le X$.}
\end{quote}

The obvious algorithm computes $\sigma(n)$ for all $n\le X$ with a sieve and tests each value for being a square. With a segmented sieve this takes time $O(X\log\log X)$ and memory $O(\sqrt X)$; with a linear sieve it takes time $O(X)$ and memory $O(X)$ \citep{CrandallPomerance}. The sequence of $\sigma$-squares is tabulated in the OEIS \citep{OEIS}, and the sieve is the natural way to extend such a table.

The sieve is wasteful. Among the integers up to $10^{13}$ only $4.2\cdot 10^{-5}$ of them are $\sigma$-squares, yet the sieve examines $\sigma(n)$ for all of them. One would like an algorithm whose running time is close to the size of the output.

\subsection*{The idea}

Every $n>1$ can be written $n=ap^e$ where $p$ is the largest prime factor of $n$ and $p\nmid a$. Since $\sigma$ is multiplicative, $\sigma(n)=\sigma(a)\sigma(p^e)$. The case $e=1$ is by far the most common, and it has a useful feature. Write $\sigma(a)=s\,u^2$ with $s$ squarefree. Then $\sigma(ap)=s u^2 (p+1)$ is a square exactly when $p+1=s\,t^2$ for an integer $t$. So once $a$ is fixed, the admissible primes $p$ form a very thin set, of size about $\sqrt{X/(as)}$ instead of $X/a$.

This turns the problem into one about the cofactors $a$ alone. The cofactors that matter are those with $a\,(\gpf(a)+1)\le X$, where $\gpf(a)$ is the largest prime factor of $a$, since $p$ has to exceed $\gpf(a)$ and still satisfy $ap\le X$. We call them \emph{nodes}. The nodes form a tree, in which the parent of $a$ is $a$ with its largest prime power removed, and the algorithm walks this tree depth first, carrying the squarefree part $s$ of $\sigma(a)$ along. The numbers $n=ap^e$ with $e\ge2$ are found on the way.

Three facts make the walk cheap, and they are part of the algorithm from the start.

\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Lookup.} For a cofactor $a>\sqrt X$ the completing prime satisfies $p\le X/a<\sqrt X$, and $p+1=s(a)t^2$ means $\sfp(p+1)=s(a)$. The primes below $\sqrt X$ are sorted once by the value $\sfp(p+1)$, and a node simply reads off its list. Every element read is a solution.
\item \emph{Pruning.} If $n=cm$ is a solution with all prime factors of $m$ larger than those of $c$, then $s(c)=s(m)\le\sigma(m)$, and $\sigma(m)$ cannot exceed about $X/c$. A cofactor $c$ whose squarefree part is larger than a computable bound is therefore the root of a subtree with no solution, and the subtree is not entered.
\item \emph{Primality.} The remaining primality tests, for numbers $st^2-1>\sqrt X$, use Miller--Rabin with three bases below $2^{32}$ and seven bases below $2^{64}$, which is deterministic in that range; for larger numbers a deterministic polynomial-time test takes its place (\cref{cor:time}).
\end{enumerate}

\subsection*{Main results}

For $X\ge1$ let $C(X)$ denote the number of $\sigma$-squares $n\le X$, and let $\cN(X)$ be the set of all nodes. The algorithm visits a subset $\cV(X)\subseteq\cN(X)$ of them.

\begin{theorem}\label{thm:main}
Algorithm~\ref{alg:main}, with an exact primality test, outputs every $\sigma$-square $n\le X$ exactly once and nothing else. It visits only nodes, $|\cV(X)|\le|\cN(X)|$, and
\[
|\cN(X)| \ll X\exp\!\Bigl(-\sqrt{\tfrac12\log X}\Bigr).
\]
The number of candidate values of $t$ examined in stage~1 is $O\bigl(X\exp(-\frac12\sqrt{\log X})\bigr)$, and the total running time is $O\bigl(X\exp(-\frac12\sqrt{\log X})(\log X+P(X))\bigr)$ operations on integers of $O(\log X)$ bits, where $P(X)$ is the number of such operations used by one deterministic primality test of an integer up to $X$. For $X<2^{64}$ the seven-base Miller--Rabin test gives $P(X)=O(\log X)$, and for arbitrary $X$ the AKS test gives $P(X)=(\log X)^{O(1)}$. The memory is $O(\sqrt X)$ words.
\end{theorem}

Two bounds for the tree are proved: the upper bound above and, separately, $|\cN(X)|=X^{1-o(1)}$ (\cref{prop:lower}). Hence the saving of the tree over $X$ is at least $\exp(\sqrt{\frac12\log X})$ and is $X^{o(1)}$, so it is subpolynomial; we do not determine its exact order. In the computed range the gain is much larger, because the asymptotic regime is reached very slowly; see \cref{sec:results}.

\begin{theorem}\label{thm:counts}
The number $C(10^k)$ of $\sigma$-squares up to $10^k$ is given in \cref{tab:counts} for $1\le k\le 14$. In particular $C(10^{14})=1\,979\,846\,639$.
\end{theorem}

\Cref{thm:counts} is a computational statement; its status is explained in \cref{sec:verification}.

\begin{theorem}\label{thm:general}
Let $f\in\{\sigma,\varphi\}$ and $k\ge2$. The method of \cref{thm:main}, with $p+1=st^2$ replaced by $p\pm1=c\,t^k$ for a suitable cofactor $c$ depending only on $a$, lists all $n\le X$ with $f(n)$ a $k$-th power, with the same tree and the same node bound.
\end{theorem}

\subsection*{Organisation}

\Cref{sec:prelim} fixes notation and proves the arithmetic lemmas on squarefree parts. \Cref{sec:reduction} contains the reduction to the tree. \Cref{sec:algorithm} describes the algorithm, with the lookup and the pruning, and proves its correctness. \Cref{sec:analysis} bounds its running time. \Cref{sec:impl,sec:verification} describe the implementation and its verification, and \cref{sec:results} the results. \Cref{sec:general} proves \cref{thm:general}. \Cref{sec:discussion} discusses limitations and open questions.

\section{Definitions and preliminaries}\label{sec:prelim}

Throughout, $p$ and $q$ denote primes. For $n\ge2$ let $\gpf(n)$ be the largest prime factor of $n$, and put $\gpf(1)=1$. For a prime $r$ let $v_r(m)$ be the exponent of $r$ in $m$.

\begin{definition}\label{def:sf}
Every positive integer $m$ can be written uniquely as $m=s\,u^2$ with $s$ squarefree and $u\ge1$. We call $s=\sfp(m)$ the \emph{squarefree part} of $m$. For squarefree $x,y$ put
\[
x\xor y=\frac{xy}{\gcd(x,y)^2}.
\]
\end{definition}

The integer $x\xor y$ is squarefree, because $x/g$ and $y/g$ with $g=\gcd(x,y)$ are coprime and squarefree. Equivalently, $x\xor y$ is the product of the primes that divide exactly one of $x$ and $y$. In particular $x\xor y=1$ if and only if $x=y$.

\begin{lemma}\label{lem:sf-mult}
For positive integers $m,n$ we have $\sfp(mn)=\sfp(m)\xor\sfp(n)$.
\end{lemma}

\begin{proof}
Write $m=su^2$ and $n=rv^2$ with $s=\sfp(m)$, $r=\sfp(n)$, and let $g=\gcd(s,r)$. Then $mn=sr\,(uv)^2=(sr/g^2)\,(guv)^2=(s\xor r)(guv)^2$, and $s\xor r$ is squarefree.
\end{proof}

\begin{lemma}\label{lem:sf-square}
Let $m\ge1$ and $s=\sfp(m)$. For a positive integer $x$, the product $mx$ is a perfect square if and only if $x=s\,t^2$ for some positive integer $t$.
\end{lemma}

\begin{proof}
If $x=st^2$ then $mx=su^2\cdot st^2=(sut)^2$. Conversely, if $mx$ is a square then $\sfp(mx)=1$, so by \cref{lem:sf-mult} we have $s\xor\sfp(x)=1$, which forces $\sfp(x)=s$. Hence $x=s\,t^2$ with $t^2=x/s$.
\end{proof}

\begin{definition}\label{def:s}
For $n\ge1$ put $s(n)=\sfp(\sigma(n))$.
\end{definition}

Since $\sigma$ is multiplicative, \cref{lem:sf-mult} gives
\begin{equation}\label{eq:s-mult}
s(ab)=s(a)\xor s(b)\qquad(\gcd(a,b)=1).
\end{equation}
Moreover $n$ is a $\sigma$-square if and only if $s(n)=1$.

\begin{example}\label{ex:small}
We have $\sigma(2)=3$, $\sigma(11)=12=3\cdot2^2$, so $s(2)=3$ and $s(11)=3$. By \eqref{eq:s-mult}, $s(22)=3\xor3=1$ and indeed $\sigma(22)=36$. Likewise $\sigma(3)=4$ gives $s(3)=1$, while $\sigma(5)=6$ and $\sigma(7)=8$ give $s(5)=6$, $s(7)=2$.
\end{example}

\section{Reduction to a tree of cofactors}\label{sec:reduction}

\begin{lemma}\label{lem:decomp}
Every integer $n>1$ has a unique representation $n=a\,p^e$ with $p=\gpf(n)$, $e=v_p(n)\ge1$ and $a=n/p^e$. Then $\gpf(a)<p$.
\end{lemma}

This is immediate. We call $a$ the \emph{cofactor} of $n$. The following proposition is the basis of the method.

\begin{proposition}\label{prop:key}
Let $a\ge1$ and let $p>\gpf(a)$ be a prime. Then $ap$ is a $\sigma$-square if and only if $p+1=s(a)\,t^2$ for some positive integer $t$, and this holds if and only if $\sfp(p+1)=s(a)$.
\end{proposition}

\begin{proof}
Since $p\nmid a$ we have $\sigma(ap)=\sigma(a)(p+1)$. Apply \cref{lem:sf-square} with $m=\sigma(a)$ and $x=p+1$. For the last equivalence: if $p+1=st^2$ with $s$ squarefree then $\sfp(p+1)=s$, and conversely $\sfp(p+1)=s$ means $p+1=st^2$.
\end{proof}

\begin{definition}\label{def:nodes}
The set of \emph{nodes} for the bound $X$ is
\[
\cN(X)=\{a\ge1:\ a\,(\gpf(a)+1)\le X\}.
\]
\end{definition}

A cofactor $a$ of some $n\le X$ with $e=1$ satisfies $a\,(\gpf(a)+1)\le ap=n\le X$, because $\gpf(a)<p$. So every cofactor of this kind is a node.

\begin{lemma}\label{lem:closed}
Let $a\in\cN(X)$, $a>1$, $q=\gpf(a)$ and $e=v_q(a)$. Then $a/q^e\in\cN(X)$.
\end{lemma}

\begin{proof}
Put $c=a/q^e$. Then $\gpf(c)<q$, so $\gpf(c)+1\le q$ and $c(\gpf(c)+1)\le cq\le cq^e=a\le a(q+1)\le X$.
\end{proof}

Thus $\cN(X)$ is a rooted tree with root $1$, in which the parent of $a>1$ is $a$ with its largest prime power removed. The children of a node $c$ are the integers $c\,q^e$ with $q>\gpf(c)$ prime, $e\ge1$, that lie in $\cN(X)$.

\begin{lemma}\label{lem:children}
Let $c\in\cN(X)$, $q>\gpf(c)$ a prime and $e\ge1$. If $cq^e\in\cN(X)$ then $cq^2\le X$ and $cq^e\le X$.
\end{lemma}

\begin{proof}
The condition reads $cq^e(q+1)\le X$. This gives $cq^e\le X$, and also $cq^2\le cq^e\cdot q\le cq^e(q+1)\le X$ in the case $e\ge 2$; for $e=1$ it gives $cq(q+1)\le X$, hence $cq^2\le X$.
\end{proof}

\section{The algorithm}\label{sec:algorithm}

\subsection{Local factors and tables}

The algorithm needs, for each prime power $q^e$ that can occur, the squarefree part $g(q,e)=\sfp(\sigma(q^e))$. Two facts about its computation are used. First, $g(q,1)=\sfp(q+1)$ for $q\le\sqrt X+3$, so all these values come from one table of squarefree parts of the integers up to $R+2$, where $R=\lfloor\sqrt X\rfloor+3$. Second, for $e\ge2$ the value $\sigma(q^e)$ is at most $2X$ and is factorised by trial division up to its cube root; see \cref{sec:impl} and \cref{app:sqfree}.

\subsection{Stage 1: completing a cofactor by one prime}

Let $a$ be a node, $\ell=\gpf(a)$, $s=s(a)$ and $h=\lfloor X/a\rfloor$. By \cref{prop:key}, the numbers $ap$ with $p>\ell$ prime, $p\le h$, that are $\sigma$-squares correspond to the primes $p=st^2-1$ in $(\ell,h]$. Two methods find them.

\emph{Search over $t$.} Run over the integers $t\ge1$ with $\ell<st^2-1\le h$ and test $st^2-1$ for primality. The number of values of $t$ is at most $\sqrt{(h+1)/s}$.

\emph{Lookup.} For a prime $p\le R$ put $r(p)=\sfp(p+1)$, and for a squarefree $m$ let $\mathcal B(m)=\{p\le R\text{ prime}:\ r(p)=m\}$, in increasing order. The sets $\mathcal B(m)$ together contain $\pi(R)$ primes, so they are built in $O(\sqrt X)$ time from the table of squarefree parts by counting sort on $m$.

\begin{lemma}\label{lem:bucket}
Let $a\in\cN(X)$ with $h=\lfloor X/a\rfloor\le R$. The primes $p$ with $\gpf(a)<p\le h$ for which $ap$ is a $\sigma$-square are exactly the elements of $\mathcal B(s(a))$ in the interval $(\gpf(a),h]$.
\end{lemma}

\begin{proof}
By \cref{prop:key}, $ap$ is a $\sigma$-square if and only if $r(p)=\sfp(p+1)=s(a)$. Since $p\le h\le R$, the prime $p$ belongs to the table.
\end{proof}

Every node with $a\ge X/R$ satisfies $h\le R$, and these are almost all nodes. For them stage~1 is a binary search in $\mathcal B(s(a))$ followed by a scan of the elements up to $h$. Every element visited is a solution, so no composite candidate is generated and no primality test is made. The number of elements visited is at most the number of values of $t$ of the first method, since each element $p$ comes from a different $t$ with $p+1=s(a)t^2$. For the remaining nodes the search over $t$ is used, and a number $p\le R$ met there is tested by a lookup in the sieve instead of a Miller--Rabin test.

\subsection{Pruning}

\begin{lemma}\label{lem:prune}
Let $c\in\cN(X)$, $\ell=\gpf(c)$, $M=\lfloor X/c\rfloor$, and let $r_1<r_2<\cdots$ be the primes larger than $\ell$. Let $K_*$ be the largest integer $k\ge0$ with $r_1r_2\cdots r_k\le M$, and put
\[
B(c)=M\prod_{j=1}^{K_*}\frac{r_j}{r_j-1}.
\]
If $s(c)>B(c)$, then there is no $\sigma$-square of the form $n=cm\le X$ with $m>1$ and every prime factor of $m$ larger than $\ell$.
\end{lemma}

\begin{proof}
Let $n=cm$ be as in the statement. Then $\gcd(c,m)=1$, and $n$ is a $\sigma$-square if and only if $s(n)=s(c)\xor s(m)=1$ by \eqref{eq:s-mult}, that is, $s(c)=s(m)$. Moreover $s(m)\le\sigma(m)$.

Let $q_1<\dots<q_k$ be the distinct prime factors of $m$, $k\ge1$. They are distinct primes larger than $\ell$, so $q_i\ge r_i$ for each $i$ (by induction: $q_1\ge r_1$, and $q_{i+1}>q_i\ge r_i$ gives $q_{i+1}\ge r_{i+1}$). Hence $r_1\cdots r_k\le q_1\cdots q_k\le m\le M$, which means $k\le K_*$.

For every prime power, $\sigma(q^e)/q^e<q/(q-1)$, and $q/(q-1)$ decreases in $q$. Therefore
\[
\frac{\sigma(m)}m<\prod_{i=1}^k\frac{q_i}{q_i-1}\le\prod_{i=1}^k\frac{r_i}{r_i-1}\le\prod_{j=1}^{K_*}\frac{r_j}{r_j-1},
\]
where the last step adds factors larger than $1$. Since $m\le M$ we obtain $s(c)=s(m)\le\sigma(m)\le B(c)$.
\end{proof}

A node $c$ is \emph{pruned} when $s(c)>B(c)$. All descendants of $c$, and all numbers produced by stage~1 at $c$ (they are $cp$ with $p>\ell$ prime), have the form $cm$ with $m>1$ and all prime factors of $m$ larger than $\ell$. So a pruned node can be skipped together with its subtree. The number $c$ itself is not lost: it is added by its parent, either by stage~1 (if $e=1$) or by stage~2 (if $e\ge2$), before the parent considers the call. If the table of primes is exhausted before $K_*$ is determined, the bound is taken to be $+\infty$ and nothing is pruned.

\begin{remark}
A weaker bound with $\ell/(\ell-K)$ in place of the product, where $K=\lfloor\log M/\log(\ell+1)\rfloor$, follows by the same proof, treating all prime factors as if they equalled $\ell+1$. It is used when $K<\ell$; when $K\ge\ell$ the denominator $\ell-K$ is not positive, the estimate $e^{K/\ell}\le1/(1-K/\ell)$ is not available, and the bound is taken to be $+\infty$, that is, nothing is pruned. The product above is smaller, but the difference is minute in practice (\cref{tab:ablation}).
\end{remark}

\subsection{Stage 2 and the algorithm}

Stage~2 extends the cofactor $a$ by a prime power $q^e$ with $q>\ell$: for every prime $q>\ell$ with $aq^2\le X$ and every exponent $e\ge1$ with $aq^e\le X$, the number $c=aq^e$ has $s(c)=s(a)\xor g(q,e)$ by \eqref{eq:s-mult}; if $e\ge2$ and $s(c)=1$ the number $c$ is a solution and is output; and if $c\in\cN(X)$ and $c$ is not pruned, the walk continues at $c$.

\begin{algorithm}
\caption{Enumeration of $\sigma$-squares up to $X$}
\label{alg:main}
\begin{algorithmic}[1]
\Require integer $X\ge2$; $R=\lfloor\sqrt X\rfloor+3$; tables of primes, of $\sfp$ and of $\mathcal B(\cdot)$
\Ensure the set of all $n\le X$ with $\sigma(n)$ a perfect square
\State $L\gets\{1\}$
\State \Call{Node}{$1,\,1,\,1,\,0$}
\State \Return $L$
\Statex
\Procedure{Node}{$a,\ \ell,\ s,\ i_0$}\Comment{$\ell=\gpf(a)$, $s=s(a)$, $q_i$ is the $i$-th prime}
    \State $h\gets\lfloor X/a\rfloor$
    \If{$s\le h+1$}\Comment{stage 1}
        \If{$h\le R$}
            \State add $a\,p$ to $L$ for every $p\in\mathcal B(s)$ with $\ell<p\le h$
        \Else
            \For{each integer $t\ge1$ with $\ell<st^2-1\le h$}
                \State $p\gets st^2-1$;\ \ \textbf{if} $p$ is prime \textbf{then} add $a\,p$ to $L$
            \EndFor
        \EndIf
    \EndIf
    \For{$i=i_0,i_0+1,\dots$ while $q_i^2\le h$}\Comment{stage 2}
        \State $q\gets q_i$,\quad $c\gets aq$,\quad $e\gets1$
        \Loop
            \State $s'\gets s\xor g(q,e)$
            \If{$e\ge2$ and $s'=1$}\ add $c$ to $L$\EndIf
            \If{$c\,(q+1)\le X$ and $s'\le B(c)$}\ \Call{Node}{$c,\,q,\,s',\,i+1$}\EndIf
            \If{$cq>X$}\ \textbf{break}\EndIf
            \State $c\gets cq$,\quad $e\gets e+1$
        \EndLoop
    \EndFor
\EndProcedure
\end{algorithmic}
\end{algorithm}

In line ``\textbf{if} $c(q+1)\le X$ and $s'\le B(c)$'' the primes $r_j$ in the definition of $B(c)$ are $q_{i+1},q_{i+2},\dots$, since $q=q_i=\gpf(c)$. Let $\cV(X)$ be the set of nodes for which \textsc{Node} is called. The test ``$p$ is prime'' is exact, so the correctness proof below does not depend on any probabilistic argument.

\subsection{Correctness}

\begin{theorem}\label{thm:correct}
For every $X\ge2$, Algorithm~\ref{alg:main} returns each $\sigma$-square $n\le X$ exactly once and returns no other integer. The procedure \textsc{Node} is called at most once for each $a\in\cN(X)$, and only for such $a$.
\end{theorem}

\begin{proof}
\emph{Calls.} The root is called once. Let a call be made for a node $c$ with $\ell=\gpf(c)$ and $s=s(c)$, and let $i_0$ be the index following that of $\ell$. Stage~2 runs over primes $q=q_i>\ell$ in increasing order and, for each, over $e=1,2,\dots$ with $cq^e\le X$; the inner loop ends exactly when $cq>X$ for the current value of $c$, that is, after the last admissible $e$. The loop over $i$ ends when $q_i^2>h=\lfloor X/c\rfloor$, equivalently $cq_i^2>X$. By \cref{lem:children}, every child of $c$ in $\cN(X)$ has the form $cq^e$ with $q>\ell$, $cq^2\le X$, $cq^e\le X$, hence is reached by the loops. A recursive call is made only if $cq^e(q+1)\le X$, that is, only for members of $\cN(X)$, and the arguments are correct because $\gpf(cq^e)=q$ and $s(cq^e)=s\xor g(q,e)$ by \eqref{eq:s-mult}. By \cref{lem:closed} every node is reached from the root along its chain of ancestors, so no node is called twice.

\emph{Output.} Consider a $\sigma$-square $n\in[2,X]$ and its decomposition $n=ap^e$ from \cref{lem:decomp}. Let $1=a_0,a_1,\dots,a_r=a$ be the chain of ancestors of $a$ in the tree; each $a_{j+1}$ is $a_j$ times a prime power with a prime larger than $\gpf(a_j)$. Every $a_j$ is a node, since $a_j(\gpf(a_j)+1)\le a(\gpf(a)+1)\le ap\le X$ for $j\le r$ (by \cref{lem:closed} and $\gpf(a)<p$). Moreover $n=a_jm_j$ with $m_j=n/a_j>1$, and all prime factors of $m_j$ are larger than $\gpf(a_j)$: they are the primes of $a/a_j$ and the prime $p$. By \cref{lem:prune}, $a_j$ is not pruned, because $n$ is a $\sigma$-square of the excluded form. Hence the calls for $a_1,\dots,a_r$ are made, and the call for $a$ is made.

\emph{Case $e=1$.} By \cref{prop:key}, $n=ap$ is a $\sigma$-square if and only if $p+1=s(a)t^2$ for some $t\ge1$, i.e.\ $\sfp(p+1)=s(a)$. The prime $p$ satisfies $\gpf(a)<p\le h$, and $p+1\le h+1$ gives $s(a)\le h+1$, so stage~1 runs at $a$. If $h\le R$, then $p$ is read from $\mathcal B(s(a))$ by \cref{lem:bucket}; otherwise $p$ is found as $st^2-1$ in the search over $t$. In both cases $n$ is added, and once, since $p$ determines $t$ and the lists have no repetitions.

\emph{Case $e\ge2$.} Here $ap^2\le n\le X$, so $p^2\le h$; the loop over $i$ reaches $q=p$ at the node $a$, and the inner loop reaches the exponent $e$ with $c=ap^e=n$. At that moment $s'=s(n)$, and $n$ is added exactly when $s'=1$.

\emph{No other output.} Stage~1 adds only numbers $ap$ with $p>\gpf(a)$ prime that are $\sigma$-squares (by \cref{prop:key} and \cref{lem:bucket}), and $ap\le X$ because $p\le h$. Stage~2 adds only $c=aq^e$ with $e\ge2$ and $s(c)=1$. By uniqueness in \cref{lem:decomp} the two kinds of additions are disjoint and each $n$ is considered at a single node. The integer $1$ is placed in $L$ at the start; no node produces it.
\end{proof}

\begin{example}\label{ex:full}
Take $X=30$, so $R=8$. The nodes are $\cN(30)=\{1,2,3,4,5,6,8\}$, since $a(\gpf(a)+1)$ equals $2,6,12,12,30,24,24$ for them and exceeds $30$ for every other $a$ (for instance $7\cdot 8=56$ and $9\cdot4=36$). The node $8$ is pruned: $s(8)=\sfp(15)=15$, while for $c=8$ we have $\ell=2$, $M=3$, $r_1=3$, $K_*=1$ and $B(8)=3\cdot\frac32=4.5$. The other nodes are visited, and \cref{tab:run30} shows stage~1 at each. For the primes up to $R=8$ the lists are $\mathcal B(1)=\{3\}$, $\mathcal B(2)=\{7\}$, $\mathcal B(3)=\{2\}$, $\mathcal B(6)=\{5\}$.

\begin{table}[ht]
\centering
\caption{Complete run of Algorithm~\ref{alg:main} for $X=30$.}
\label{tab:run30}
\begin{tabular}{rrrrrll}
\toprule
$a$ & $\gpf(a)$ & $\sigma(a)$ & $s(a)$ & $h$ & method & primes $p\in(\gpf(a),h]$\\
\midrule
1 & 1 & 1 & 1 & 30 & search over $t$ & $3$ \\
2 & 2 & 3 & 3 & 15 & search over $t$ & $11$ \\
3 & 3 & 4 & 1 & 10 & search over $t$ & none\\
4 & 2 & 7 & 7 & 7 & lookup, $\mathcal B(7)=\emptyset$ & none\\
5 & 5 & 6 & 6 & 6 & lookup, $\mathcal B(6)=\{5\}$ & none ($5\not>5$)\\
6 & 3 & 12 & 3 & 5 & lookup, $\mathcal B(3)=\{2\}$ & none ($2\not>3$)\\
\bottomrule
\end{tabular}
\end{table}

Stage~2 at the root tries $q=2,3,5$; the prime powers $4,8,16$, $9,27$ and $25$ have $\sigma$-values $7,15,31,13,40,31$, none a square. The output is $\{1,3,22\}$, the three $\sigma$-squares up to $30$. The sieve would have computed $\sigma(n)$ for all $30$ integers; the algorithm made $6$ calls of \textsc{Node}. For $X=100$ the node $a=2$ has $h=50$, and the search over $t$ for $p=3t^2-1$ finds $11$ and $47$, giving $22$ and $94$ with $\sigma(94)=3\cdot48=144$; stage~2 at the root finds $81=3^4$ with $\sigma(81)=121$.
\end{example}

\section{Running time}\label{sec:analysis}

By \cref{thm:correct}, the visited nodes form a subset $\cV(X)\subseteq\cN(X)$, and all bounds below are proved for $\cN(X)$.

\subsection{The size of the tree}

Let $\Psi(Z,y)$ denote the number of integers $m$ with $1\le m\le Z$ all of whose prime factors are at most $y$, and $\Psi(Z,y)=0$ for $Z<1$. We use the classical estimate for smooth numbers \citep[Theorem III.5.1]{Tenenbaum}: uniformly for $Z\ge y\ge2$,
\begin{equation}\label{eq:psi}
\Psi(Z,y)\ll Z\,e^{-u/2},\qquad u=\frac{\log Z}{\log y}.
\end{equation}
(The estimate goes back to de Bruijn \citep{deBruijn}.) Put
\[
S(X)=\sum_{p\le X}\Psi\!\Bigl(\frac{X}{p^2},\,p\Bigr),
\]
the sum running over primes.

\begin{proposition}\label{prop:nodes}
For $X\ge2$ we have $|\cN(X)|\le 1+S(X)$, and
\[
S(X)\ll X\exp\!\Bigl(-\sqrt{\tfrac12\log X}\Bigr).
\]
\end{proposition}

\begin{proof}
Let $a\in\cN(X)$, $a>1$ and $p=\gpf(a)$. Write $a=pb$; then $b$ has all its prime factors at most $p$, and $a(p+1)\le X$ gives $b\le X/(p(p+1))\le X/p^2$. The pair $(p,b)$ determines $a$, so $|\cN(X)|-1\le S(X)$.

For the bound on $S(X)$ put $L=\sqrt{\tfrac12\log X}$ and $Y=e^{L}$. We may assume $X$ is large; then $Y\le X^{1/3}$.

For primes $p>Y$ we use $\Psi(Z,p)\le Z$, which gives
\[
\sum_{p>Y}\Psi\!\Bigl(\frac X{p^2},p\Bigr)\le X\sum_{m>Y}\frac1{m^2}\le\frac{2X}{Y}=2Xe^{-L}.
\]
For primes $p\le Y$ we have $p\le X/p^2$, and \eqref{eq:psi} applies with $Z=X/p^2$ and
\[
u=\frac{\log X-2\log p}{\log p}=\frac{\log X}{\log p}-2\ \ge\ \frac{\log X}{L}-2=2L-2,
\]
because $\log X=2L^2$. Hence
\[
\sum_{p\le Y}\Psi\!\Bigl(\frac X{p^2},p\Bigr)\ll\sum_{p\le Y}\frac{X}{p^2}\,e^{1-L}\le e\,\frac{\pi^2}{6}\,X e^{-L}.
\]
Adding the two parts gives $S(X)\ll Xe^{-L}$.
\end{proof}

\begin{proposition}\label{prop:loops}
Let $W(X)$ be the number of triples $(a,q,e)$ with $a\in\cN(X)$, $q>\gpf(a)$ prime, $e\ge1$, $aq^2\le X$ and $aq^e\le X$. Then $W(X)\le 2S(X)$. Stage~2 of Algorithm~\ref{alg:main} performs at most $W(X)$ passes through its inner loop and at most $|\cN(X)|$ further tests that terminate the loop over $i$.
\end{proposition}

\begin{proof}
The passes of the inner loop are among the triples in the statement, by the loop conditions. Split the triples by $e$. If $e=1$, put $b=a$; then $b$ has all prime factors below $q$ and $bq^2\le X$, so $b\le X/q^2$ and $b$ is counted by $\Psi(X/q^2,q)$. The pair $(q,b)$ determines $(a,q,1)$. If $e\ge2$, put $b=aq^{e-2}$; it is $q$-smooth, $b\le X/q^2$ because $aq^e\le X$, and $(q,b)$ determines $e=2+v_q(b)$ and $a=b/q^{e-2}$. In both cases we obtain an injection into the set counted by $S(X)$, so each case contributes at most $S(X)$.
\end{proof}

Every pass costs $O(1)$ arithmetic operations on integers of size $O(X)$, plus one greatest common divisor of $O(\log X)$ steps and one evaluation of the pruning bound, which multiplies at most $K_*\le\log_2X$ primes.

\begin{proposition}\label{prop:lower}
$|\cN(X)|=X^{1-o(1)}$ as $X\to\infty$.
\end{proposition}

\begin{proof}
Fix $A>1$ and put $y=(\log X)^A$. Every $y$-smooth integer $a\le X/(y+1)$ satisfies $a(\gpf(a)+1)\le a(y+1)\le X$, so it lies in $\cN(X)$. The classical asymptotic $\Psi(Z,(\log Z)^A)=Z^{1-1/A+o(1)}$ \citep[Chapter III.5]{Tenenbaum} gives $|\cN(X)|\ge X^{1-1/A-o(1)}$. Since $A$ is arbitrary, the claim follows.
\end{proof}

So the tree cannot be shrunk to $X^{\beta}$ with $\beta<1$ by changes in the way it is traversed, and, together with \cref{prop:nodes}, the saving of the tree over $X$ lies between $\exp(\sqrt{\frac12\log X})$ and $X^{o(1)}$; the exact order is not determined by these two bounds. Pruning removes nodes from $\cN(X)$ but, as the measurements in \cref{sec:results} show, it reduces the visited tree by a constant factor only.

\subsection{The search over $t$}

Let $\tau(a)$ be the number of values of $t$ examined at a node $a$ in stage~1, and $T(X)=\sum_{a\in\cN(X)}\tau(a)$. With $h=\lfloor X/a\rfloor$ and $s=s(a)\ge1$,
\begin{equation}\label{eq:tau}
\tau(a)\le\Bigl\lfloor\sqrt{\frac{h+1}{s(a)}}\Bigr\rfloor\le\sqrt{\frac Xa+1},
\end{equation}
and $\tau(a)=0$ unless $s(a)\le h+1$. The elements read from $\mathcal B(s(a))$ at a node with $h\le R$ are at most $\tau(a)$ in number, as noted above, so the bounds below cover both methods of stage~1.

\begin{lemma}\label{lem:weighted}
There are absolute constants $C_1,C_2$ such that the following hold, where $H(B,p)=\sum b^{-1/2}$ is taken over the integers $1\le b\le B$ with $\gpf(b)\le p$.
\begin{enumerate}[label=(\alph*),nosep]
\item For primes $p\le7$ and all $B\ge1$ we have $H(B,p)\le C_2$.
\item For primes $p\ge11$ and real $B\ge p$ we have $H(B,p)\le\sqrt p+C_1\sqrt B\,e^{-u/2}$, where $u=\log B/\log p$.
\item For all $p$ and $B\ge1$ we have $H(B,p)\le2\sqrt B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The Euler product gives $H(B,p)\le\prod_{q\le7}(1-q^{-1/2})^{-1}=:C_2$. (c) holds because $\sum_{b\le B}b^{-1/2}\le2\sqrt B$.

(b) Let $\Psi(w)=\Psi(w,p)$. Partial summation gives
\[
H(B,p)=\Psi(B)B^{-1/2}+\frac12\int_1^B\Psi(w)\,w^{-3/2}\,dw.
\]
By \eqref{eq:psi} there is an absolute constant $C$ with $\Psi(w)\le Cw\,e^{-\log w/(2\log p)}$ for $w\ge p$, and $\Psi(w)\le w$ for $w<p$. The first term is at most $C\sqrt B\,e^{-u/2}$. The part of the integral over $[1,p]$ is at most $\frac12\int_1^pw^{-1/2}dw\le\sqrt p$. For the part over $[p,B]$ we substitute $w=e^v$:
\[
\frac C2\int_p^Bw^{-1/2}e^{-\frac{\log w}{2\log p}}dw=\frac C2\int_{\log p}^{\log B}e^{\kappa v}\,dv\le\frac{C}{2\kappa}\,e^{\kappa\log B},\qquad\kappa=\frac12-\frac1{2\log p}.
\]
For $p\ge11$ we have $\kappa\ge\frac14$, and $e^{\kappa\log B}=\sqrt B\,e^{-u/2}$. Hence $H(B,p)\le\sqrt p+3C\sqrt B\,e^{-u/2}$.
\end{proof}

\begin{proposition}\label{prop:tstage}
$T(X)\ll X\exp\bigl(-\tfrac12\sqrt{\log X}\bigr)$. Consequently the number of primality tests made by Algorithm~\ref{alg:main} is $O\bigl(X\exp(-\tfrac12\sqrt{\log X})\bigr)$.
\end{proposition}

\begin{proof}
By \eqref{eq:tau}, $\tau(a)\le1+\sqrt{X/a}$ for every node $a$, and $\tau(1)\le\sqrt{X+1}$. For a node $a>1$ with $p=\gpf(a)$ write $a=pb$ as in the proof of \cref{prop:nodes}: then $\gpf(b)\le p$ and $b\le X/p^2$, and $(p,b)$ determines $a$. Therefore
\[
T(X)\le\sqrt{X+1}+|\cN(X)|+\sqrt X\sum_{p\le\sqrt X}p^{-1/2}\,H\!\Bigl(\frac X{p^2},p\Bigr).
\]
The first two terms are $O(X\exp(-\sqrt{\frac12\log X}))$ by \cref{prop:nodes}. Put $Y=\exp(\sqrt{\log X})$; for large $X$ we have $Y\le X^{1/3}$. We split the sum over $p$ into three ranges.

\emph{Primes $p\le7$.} By \cref{lem:weighted}(a) they contribute at most $4C_2\sqrt X$.

\emph{Primes $Y<p\le\sqrt X$.} By \cref{lem:weighted}(c), $H(X/p^2,p)\le2\sqrt X/p$, so the contribution is at most $2X\sum_{p>Y}p^{-3/2}\le6XY^{-1/2}=6X\exp(-\tfrac12\sqrt{\log X})$.

\emph{Primes $11\le p\le Y$.} Here $B=X/p^2\ge p$ since $p\le X^{1/3}$, and $u=\log B/\log p=\log X/\log p-2\ge\log X/\log Y-2=\sqrt{\log X}-2$. By \cref{lem:weighted}(b),
\[
\sqrt X\,p^{-1/2}H\!\Bigl(\frac X{p^2},p\Bigr)\le\sqrt X+C_1X\,p^{-3/2}e^{-u/2}\le\sqrt X+C_1e\,X\,p^{-3/2}\exp\bigl(-\tfrac12\sqrt{\log X}\bigr).
\]
Summing over $p\le Y$ gives at most $\sqrt X\,Y+C_1e\,\zeta(3/2)\,X\exp(-\frac12\sqrt{\log X})$, and $\sqrt XY=X\exp(-\frac12\log X+\sqrt{\log X})\le X\exp(-\frac12\sqrt{\log X})$ once $\sqrt{\log X}\ge3$.

Adding the four estimates proves the bound. Each value of $t$ gives at most one primality test.
\end{proof}

\begin{corollary}\label{cor:time}
Algorithm~\ref{alg:main} performs $O\bigl(X\exp(-\tfrac12\sqrt{\log X})\,(\log X+P(X))\bigr)$ operations on integers of $O(\log X)$ bits, where $P(X)$ is the number of such operations used by one deterministic primality test of an integer up to $X$.
\end{corollary}

\begin{proof}
The tree and the loops cost $O(|\cN(X)|+S(X))$ passes, each of $O(\log X)$ steps (\cref{prop:nodes,prop:loops}). Stage~1 costs at most $T(X)$ candidates (\cref{prop:tstage}); each costs $O(1)$ for a lookup or a sieve test and $P(X)$ operations for a primality test, and the binary searches in $\mathcal B(\cdot)$ cost $O(\log X)$ per node. Precomputing the tables takes $O(\sqrt X\log X)$ operations for the sieve of squarefree parts and the lists $\mathcal B(\cdot)$, and $O(X^{5/6})$ for the cube-root factorisations of the values $\sigma(q^e)$. All these are $O(X\exp(-\frac12\sqrt{\log X})(\log X+P(X)))$, since $X^{5/6}$ is of smaller order.
\end{proof}

\begin{remark}\label{rem:primality}
The quantity $P(X)$ depends on the primality test, and this is the only place where the size of $X$ enters beyond $\log X$. For $X<2^{64}$, which covers every computation in this paper, the seven bases of Sinclair \citep{Sinclair} make the Miller--Rabin test deterministic and use seven modular exponentiations, so $P(X)=O(\log X)$ with $64$-bit words and the bound of \cref{cor:time} reads $O(X\exp(-\frac12\sqrt{\log X})\log X)$. For arbitrary $X$ a deterministic polynomial-time test is needed; the AKS test \citep{AKS} gives $P(X)=(\log X)^{O(1)}$ (in bit operations, with a larger exponent), and then the running time is $X\exp(-\frac12\sqrt{\log X})(\log X)^{O(1)}$. Under the generalised Riemann hypothesis, Miller--Rabin with all bases up to $O(\log^2p)$ is deterministic \citep{Miller}, which gives a smaller polynomial. The correctness of \cref{alg:main} does not depend on the choice of test, as long as it is exact. The programs of \cref{sec:impl} are guaranteed correct only for $X\le10^{15}$, where the arithmetic also fits into $64$-bit words.
\end{remark}

\Cref{prop:tstage} has the constant $\frac12$ in the exponent, where \cref{prop:nodes} has $\sqrt{1/2}$, but the same shape. It uses no information on $s(a)$ beyond $s(a)\ge1$. The size of $s(a)$ does matter in practice, as \cref{tab:productive} below shows; this is discussed in \cref{sec:discussion}.

\emph{Proof of the rest of \cref{thm:main}.} The correctness is \cref{thm:correct}. The bounds on the tree are \cref{prop:nodes}, on the time \cref{prop:tstage} and \cref{cor:time}. The memory is $O(\sqrt X)$: the algorithm stores the primes up to $\sqrt X+3$, the table of squarefree parts, the lists $\mathcal B(\cdot)$, the cached values $g(q,2)$ for primes $q\le\sqrt X+3$ and $g(q,e)$ for $e\ge3$, $q\le X^{1/3}$, and a recursion stack of depth at most $\log_2X$. \qed

\section{Implementation}\label{sec:impl}

We implemented the algorithm in C (about $230$ lines) and, for cross-checks, in Python with NumPy. For the measurements of \cref{sec:results} we also kept a \emph{plain} C version, in which the lookup, the pruning and the reduced set of bases are switched off and the twelve bases are used throughout; it is the same program as the algorithm of this paper without ingredients (i)--(iii) of \cref{sec:intro}. This section lists the points where the implementation has to be careful.

\paragraph{Prime tables.} The primes up to $R=\lfloor\sqrt X\rfloor+3$ are produced by a sieve of Eratosthenes. The array $\sfp(m)$ for $m\le R+2$ is produced by dividing out squares: for each prime $r$ and each $j\ge1$ with $r^{2j}\le R+2$ the entries divisible by $r^{2j}$ are divided by $r^2$. The lists $\mathcal B(m)$ are stored in one array of $\pi(R)$ entries with an offset table indexed by $m$.

\paragraph{Local factors.} The values $g(q,2)$ are computed once for every prime $q\le R$ and stored; the values $g(q,e)$ with $e\ge3$ are computed once for every $q\le X^{1/3}$ and every $e$ with $q^e\le X$. Each is obtained by the cube-root routine of \cref{app:sqfree}, which divides $\sigma(q^e)\le2X$ by the primes up to $(2X)^{1/3}$ and then decides on the cofactor with one test for a perfect square.

\paragraph{Primality.} A number $p=st^2-1\le R$ is tested by a lookup in the sieve. A larger number is first checked against the primes up to $37$ by trial division and then by Miller--Rabin \citep{Miller,Rabin}: with the bases $2,7,61$, deterministic for $p<4\,759\,123\,141$ \citep{Jaeschke}, using $64$-bit arithmetic for $p<2^{32}$; and with the seven bases $2$, $325$, $9375$, $28178$, $450775$, $9780504$, $1795265022$, deterministic for all $p<2^{64}$ \citep{Sinclair}, with $128$-bit modular products. The plain version uses the twelve bases $2,3,\dots,37$, deterministic for $p<3.18\cdot10^{23}$ \citep{SorensonWebster}. Since $p\le X$, the tests are exact for $X<2^{64}$; the programs are restricted to $X\le10^{15}$ by the overflow analysis below, so no primality test used in a computation of this paper is probabilistic (\cref{rem:primality}).

\paragraph{The pruning bound.} The bound $B(c)$ is evaluated only when $s(c)>M=\lfloor X/c\rfloor$, since otherwise $s(c)\le B(c)$ holds trivially. The primes $r_1,r_2,\dots$ are read from the table of primes, starting at the successor of $\gpf(c)$, and multiplied while the product stays at most $M$; the factors $r_j/(r_j-1)$ are accumulated in double precision, and the bound is rounded up with a relative margin of $10^{-9}$ and an absolute margin of $2$, so that rounding can only make the test less aggressive. If the table is exhausted the bound is infinite.

\paragraph{Overflow.} For $X$ up to $10^{15}$ all quantities in \cref{alg:main} fit into $64$-bit words provided the loop conditions are written with divisions rather than products. The C code uses $q_i^2\le h$ in the form $q\le\lfloor h/q\rfloor$, $c(q+1)\le X$ in the form $c\le\lfloor X/(q+1)\rfloor$, and $cq>X$ in the form $c>\lfloor X/q\rfloor$. Without this, products such as $aq^2$ can exceed $2^{64}$ already at $X=10^{13}$.

\paragraph{Reference sieve.} For comparison we wrote a segmented sieve in C. It processes blocks of $2^{20}$ integers, factors each block with the primes up to $\sqrt X$, forms $\sigma$ from the exponents and tests the result for squareness with a floating-point root followed by an exact integer check.

\section{Verification}\label{sec:verification}

The following checks were made.

\begin{enumerate}[label=(\roman*),nosep]
\item The Python implementation was compared with a NumPy segmented sieve. The two lists of $\sigma$-squares are identical for $X=10^4,\dots,10^8$.
\item The C program was compared with the C sieve. The counts agree for $X=10^{8}$, $X=10^{9}$ and $X=10^{10}$.
\item The C program and the Python implementation were compared for all powers of ten from $10^4$ to $10^{11}$. The counts agree.
\item The plain and the final C versions agree for every power of ten from $10^{4}$ to $10^{13}$.
\end{enumerate}

The counts for $X=10^{12}$ and $X=10^{13}$ were obtained by the plain and by the final program, which agree. The two programs share the walk over the tree and the tables of squarefree parts, but differ in stage~1 for large nodes (search over $t$ against lookup), in the primality test and in the pruning, so this is a partial cross-check. The count for $X=10^{14}$ comes from the final program alone (the plain version was not run there). Two defects of earlier versions, a trial-division bound that was too small for $\sigma(q^e)$ and products that overflowed $64$ bits, were found by inspection during preparation of this paper and corrected before the final runs; the counts did not change at any $X\le10^{10}$. An initial version of the primality test that did not skip a base equal to $p$ itself gave wrong counts and was fixed; this is the kind of error that check (iv) detects.

\subsection{Computing environment}

All timings were taken on a single core of a cloud virtual machine with $3$ GB of memory, under Linux, with GCC $13.3$ at \code{-O2} and Python $3.12$. Times are wall-clock seconds for one run; the machine was otherwise idle. The numbers are meant for comparing the programs on the same machine rather than as absolute figures. The speed of the virtual machine drifted by up to $30\%$ between sessions, so every comparison in the tables is between runs made in the same session; the plain version at $X=10^{13}$ was not timed for this reason.

\section{Results}\label{sec:results}

\subsection{The counting function}

\Cref{tab:counts} gives $C(X)$ at powers of ten, together with the ratio $C(10^k)/C(10^{k-1})$. The ratio decreases slowly: it is $4.99$ at $k=6$ and $4.76$ at $k=14$. Taking the logarithm to base ten of the ratio, the local exponent in $C(X)\approx X^{\beta}$ is $0.698$ at $k=6$ and $0.677$ at $k=14$. We make no claim about the limit.

\begin{table}[ht]
\centering
\caption{Number $C(10^k)$ of integers $n\le10^k$ for which $\sigma(n)$ is a perfect square.}
\label{tab:counts}
\begin{tabular}{rrrr}
\toprule
$k$ & $C(10^k)$ & ratio to previous & $\log_{10}$ of ratio\\
\midrule
1 & 2 & -- & --\\
2 & 7 & 3.500 & 0.544\\
3 & 45 & 6.429 & 0.808\\
4 & 270 & 6.000 & 0.778\\
5 & 1\,377 & 5.100 & 0.708\\
6 & 6\,871 & 4.990 & 0.698\\
7 & 33\,626 & 4.894 & 0.690\\
8 & 163\,181 & 4.853 & 0.686\\
9 & 789\,996 & 4.841 & 0.685\\
10 & 3\,805\,374 & 4.817 & 0.683\\
11 & 18\,260\,144 & 4.799 & 0.681\\
12 & 87\,326\,567 & 4.782 & 0.680\\
13 & 416\,348\,054 & 4.768 & 0.678\\
14 & 1\,979\,846\,639 & 4.755 & 0.677\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Work and running time}

\Cref{tab:work} compares the plain version with the final program. For the plain version, the nodes are all of $\cN(X)$ and ``stage~1'' is the number of values $t$ tested. For the final program, the nodes are $\cV(X)$ and ``stage~1'' is the number of elements read from the lists plus the number of values $t$ tested.

\begin{table}[ht]
\centering
\caption{Work and time (seconds, one core). Plain: no lookup, no pruning, twelve bases. Final: Algorithm~\ref{alg:main}.}
\label{tab:work}
\begin{tabular}{r rrr rrr r}
\toprule
 & \multicolumn{3}{c}{plain} & \multicolumn{3}{c}{final} & \\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
$X$ & nodes & stage~1 & time & nodes & stage~1 & time & gain\\
\midrule
$10^{6}$ & 8\,915 & 25\,191 & 0.008 & 5\,057 & 19\,613 & 0.004 & 1.9$\times$ \\
$10^{7}$ & 44\,351 & 135\,800 & 0.033 & 23\,972 & 97\,705 & 0.009 & 3.9$\times$ \\
$10^{8}$ & 226\,204 & 718\,465 & 0.18 & 114\,457 & 474\,833 & 0.037 & 4.8$\times$ \\
$10^{9}$ & 1\,179\,280 & 3\,736\,587 & 0.93 & 548\,258 & 2\,260\,282 & 0.18 & 5.1$\times$ \\
$10^{10}$ & 6\,275\,337 & 19\,170\,420 & 5.06 & 2\,628\,754 & 10\,581\,464 & 0.94 & 5.4$\times$ \\
$10^{11}$ & 34\,026\,919 & 97\,252\,174 & 25.9 & 12\,618\,459 & 48\,904\,829 & 5.01 & 5.2$\times$ \\
$10^{12}$ & 187\,685\,251 & 488\,952\,265 & 133.2 & 60\,608\,963 & 224\,035\,377 & 27.0 & 4.9$\times$ \\
$10^{13}$ & 1\,051\,512\,788 & 2\,439\,936\,819 & -- & 291\,265\,472 & 1\,018\,975\,544 & 145.2 & -- \\
$10^{14}$ & -- & -- & -- & 1\,399\,686\,567 & 4\,608\,545\,878 & 814.0 & -- \\
\bottomrule
\end{tabular}
\end{table}

Between $10^{9}$ and $10^{14}$ the time of the final program grows by a factor of about 5.3 per decade, so it behaves like $X^{0.73}$. The number of values in stage~1 grows by about $4.6$ per decade and the count of solutions by $4.8$. The final program is therefore close to the size of the output in this range, though \cref{prop:lower} says this cannot persist: the exponent of the node count of $\cN(X)$ tends to $1$.

\subsection{Where the gain comes from}

\Cref{tab:ablation} switches the three ingredients on one after another at $X=10^{10}$, where the plain program needs $5.07$ s.

\begin{table}[ht]
\centering
\caption{Effect of the ingredients at $X=10^{10}$ (seconds, mean of two runs). The last three rows differ by less than $0.02$ s.}
\label{tab:ablation}
\begin{tabular}{lrrr}
\toprule
version & nodes visited & time & gain over plain\\
\midrule
plain (twelve bases) & 6\,275\,337 & 5.07 & --\\
$+$ fewer bases (iii) & 6\,275\,337 & 1.75 & 2.9$\times$\\
$+$ lookup (i) & 6\,275\,337 & 0.97 & 5.2$\times$\\
$+$ pruning, bound $\ell/(\ell-K)$ (ii) & 2\,629\,491 & 0.97 & 5.2$\times$\\
$+$ pruning, bound with $r_1\cdots r_{K_*}$ (final) & 2\,628\,754 & 0.97 & 5.2$\times$\\
\bottomrule
\end{tabular}
\end{table}

Most of the gain comes from the primality test and from the lookup, that is, from stage~1: without stage~1 the walk over the tree takes about one tenth of the time of the plain version. Pruning removes $58\%$ of the nodes, but the tree is cheap, so the effect on the time is not measurable. The sharper bound of \cref{lem:prune} is correct and removes a few more nodes than the weaker bound ($737$ at $10^{10}$, $3\,616$ at $10^{12}$, $8\,578$ at $10^{13}$), without a measurable effect on the time. After pruning the tree has about $0.7$ nodes per solution, so there is little left to prune by the size of $s(c)$.

\subsection{Comparison with the sieve}

\Cref{tab:compare} compares the final program with the segmented sieve written for this paper. The sieve was run up to $10^{10}$ in the same session as the final program; for larger $X$ its time is extrapolated linearly from the value at $10^{10}$ and marked by a tilde.

\begin{table}[ht]
\centering
\caption{Final program against the segmented sieve, seconds on one core. Entries marked $\sim$ are extrapolated.}
\label{tab:compare}
\begin{tabular}{rrrr}
\toprule
$X$ & sieve & Algorithm~\ref{alg:main} & speed-up\\
\midrule
$10^{8}$ & 3.58 & 0.037 & 97$\times$ \\
$10^{9}$ & 38.3 & 0.18 & 212$\times$ \\
$10^{10}$ & 381.5 & 0.94 & 408$\times$ \\
$10^{11}$ & $\sim$3\,820 & 5.01 & $\sim$760$\times$ \\
$10^{12}$ & $\sim$38\,150 & 27.0 & $\sim$1\,410$\times$ \\
$10^{13}$ & $\sim$381\,500 & 145.2 & $\sim$2\,630$\times$ \\
$10^{14}$ & $\sim$3\,815\,000 & 814.0 & $\sim$4\,690$\times$ \\
\bottomrule
\end{tabular}
\end{table}

The speed-up grows with $X$, but only as a power of $X$ in this range, not as the slowly growing factor $\exp(\sqrt{\frac12\log X})$ that the proved bound guarantees. The comparison is with a plain segmented sieve. A sieve with a wheel, with vectorisation, or on several cores would be faster by a constant factor, and the same holds for the new algorithm.

\subsection{The node bound against the data}

\Cref{tab:bound} compares the number of nodes of $\cN(X)$, the unpruned tree, with the quantity $X\exp(-\sqrt{\frac12\log X})$ from \cref{prop:nodes}. The ratio is below $1$ throughout and decreases from $0.12$ at $10^{6}$ to $0.005$ at $10^{13}$. The bound is therefore valid with constant $1$ in the computed range, but it is far from tight there: the true node count grows more slowly than the bound over this range. This is the behaviour one expects when the asymptotic regime for smooth numbers has not been reached, and it is the reason why the measured exponent $0.74$ of the node count lies well below the limit exponent $1$ given by \cref{prop:lower}.

\begin{table}[ht]
\centering
\caption{Number of nodes of $\cN(X)$ against the bound $X\exp(-\sqrt{\frac12\log X})$.}
\label{tab:bound}
\begin{tabular}{rrrr}
\toprule
$X$ & $|\cN(X)|$ & $X\exp(-\sqrt{\frac12\log X})$ & ratio\\
\midrule
$10^{6}$ & 8\,915 & $7.2\cdot10^{4}$ & 0.123\\
$10^{7}$ & 44\,351 & $5.8\cdot10^{5}$ & 0.076\\
$10^{8}$ & 226\,204 & $4.8\cdot10^{6}$ & 0.047\\
$10^{9}$ & 1\,179\,280 & $4.0\cdot10^{7}$ & 0.030\\
$10^{10}$ & 6\,275\,337 & $3.4\cdot10^{8}$ & 0.019\\
$10^{11}$ & 34\,026\,919 & $2.8\cdot10^{9}$ & 0.012\\
$10^{12}$ & 187\,685\,251 & $2.4\cdot10^{10}$ & 0.008\\
$10^{13}$ & 1\,051\,512\,788 & $2.1\cdot10^{11}$ & 0.005\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Nodes that enter stage 1}

\Cref{tab:productive} counts, for the unpruned tree and $X=10^6,\dots,10^9$, the nodes with $a\le\sqrt X$ and with $a>\sqrt X$, and among them the \emph{productive} nodes, those with $s(a)\le X/a+1$, for which stage~1 has at least one candidate. Almost all small nodes are productive, as expected, but so is about half of the large ones. A large node $a>\sqrt X$ has a small largest prime factor, so $\sigma(a)$ is a product of many small factors $\sigma(q^e)$ and its squarefree part is small more often than for a typical integer of its size. This explains why the number of values in stage~1 of the plain version is about three times the number of nodes (\cref{tab:work}), and it shows that a bound for $T(X)$ cannot come from the rarity of nodes with small $s(a)$.

\begin{table}[ht]
\centering
\caption{Nodes of $\cN(X)$ by size and by whether stage~1 is entered ($s(a)\le X/a+1$).}
\label{tab:productive}
\begin{tabular}{rrrrr}
\toprule
$X$ & nodes $a\le\sqrt X$ & productive & nodes $a>\sqrt X$ & productive\\
\midrule
$10^{6}$ & 1\,000 & 985 & 7\,915 & 4\,022\\
$10^{7}$ & 3\,162 & 3\,115 & 41\,189 & 20\,715\\
$10^{8}$ & 10\,000 & 9\,877 & 216\,204 & 104\,172\\
$10^{9}$ & 31\,622 & 31\,306 & 1\,147\,658 & 515\,658\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Contribution of stage 2}

Stage~2 produces the solutions whose largest prime factor appears with exponent at least two, and stage~1 produces all the others. \Cref{tab:stage2} shows that stage~2 accounts for a tiny part of the output.

\begin{table}[ht]
\centering
\caption{Solutions $n\le10^j$ with $\gpf(n)^2\mid n$ (found in stage~2), among all solutions.}
\label{tab:stage2}
\begin{tabular}{rrr}
\toprule
$j$ & all solutions & with $\gpf(n)^2\mid n$\\
\midrule
4 & 270 & 6\\
5 & 1\,377 & 8\\
6 & 6\,871 & 20\\
7 & 33\,626 & 53\\
8 & 163\,181 & 199\\
\bottomrule
\end{tabular}
\end{table}

The fraction is below $0.2\%$ at $10^{8}$. This is the expected behaviour, since a number $n=ap^e$ with $e\ge2$ and $p=\gpf(n)$ has $p\le\sqrt{X/a}$, which is a thin set compared with the primes in $(\gpf(a),X/a]$ available for $e=1$.

\subsection{Selected solutions}

Among the $45$ solutions up to $1000$, the value $\sigma(n)=144$ occurs five times, for $n=66,70,94,115,119$. Exactly three solutions up to $1000$ have a largest prime factor of exponent at least two, namely $81=3^4$, $343=7^3$ and $400=2^4\cdot5^2$, with $\sigma$-values $121$, $400$ and $961$; these are found in stage~2 of the algorithm, and the remaining $42$ solutions (other than $n=1$, which is added at the start) are found in stage~1.

\section{Other multiplicative functions and other powers}\label{sec:general}

The only properties of $\sigma$ and of the exponent $2$ that the proofs of \cref{thm:correct} and \cref{lem:prune} use are multiplicativity, a formula for the value on a prime $p\nmid a$, and a description of the multipliers $x$ for which $mx$ is a square. All three have analogues; the lookup and the pruning carry over for $k=2$ in the same way, and for general $k$ we describe the plain tree.

For an integer $k\ge2$ and a positive integer $m$ let
\[
c_k(m)=\prod_{r}r^{(-v_r(m))\bmod k},
\]
where the product is over primes and the exponent is taken in $\{0,\dots,k-1\}$. For $k=2$ we have $c_2(m)=\sfp(m)$.

\begin{lemma}\label{lem:kth}
Let $m\ge1$. For a positive integer $x$, the product $mx$ is a $k$-th power if and only if $x=c_k(m)\,t^k$ for some positive integer $t$.
\end{lemma}

\begin{proof}
The product $mx$ is a $k$-th power if and only if $v_r(m)+v_r(x)\equiv0\pmod k$ for every prime $r$, that is, $v_r(x)\equiv(-v_r(m))\bmod k$. Since $v_r(x)\ge0$, this says that $v_r(x)\ge v_r(c_k(m))$ and $v_r(x)-v_r(c_k(m))\equiv0\pmod k$ for all $r$, and the latter is equivalent to $x/c_k(m)$ being a $k$-th power of an integer.
\end{proof}

Let $f$ be $\sigma$ or $\varphi$. For $p\nmid a$ we have $\sigma(ap)=\sigma(a)(p+1)$ and $\varphi(ap)=\varphi(a)(p-1)$. Put $\varepsilon=+1$ for $\sigma$ and $\varepsilon=-1$ for $\varphi$, so that $f(ap)=f(a)(p+\varepsilon)$.

\begin{proposition}\label{prop:key-general}
Let $a\ge1$ and $p>\gpf(a)$ be a prime. Then $f(ap)$ is a $k$-th power if and only if $p+\varepsilon=c_k(f(a))\,t^k$ for some positive integer $t$.
\end{proposition}

\begin{proof}
Apply \cref{lem:kth} with $m=f(a)$ and $x=p+\varepsilon$.
\end{proof}

The vector of exponents $\bigl(v_r(f(a))\bmod k\bigr)_r$ is additive over coprime factors, because $f$ is multiplicative. It plays the role of $s(a)$. The function $f(q^e)$ equals $\sigma(q^e)$ or $q^{e-1}(q-1)$, and the tree $\cN(X)$ of \cref{def:nodes} and its closure properties do not depend on $f$.

\begin{proof}[Proof of \cref{thm:general}]
Replace $s(a)$ by the exponent vector, $s\xor g$ by addition of exponent vectors modulo $k$, the condition $s'=1$ by the vanishing of the vector, and stage~1 by the enumeration of $p=c_k(f(a))t^k-\varepsilon$ in $(\gpf(a),X/a]$. The proof of \cref{thm:correct} (without pruning and lookup) goes through word by word, with \cref{prop:key-general} in place of \cref{prop:key}. The node set and its size do not depend on $f$ and $k$, so \cref{prop:nodes} applies.
\end{proof}

The enumeration over $t$ is shorter for $k\ge3$ since $t\le\bigl((X/a+\varepsilon)/c_k\bigr)^{1/k}$, and $c_k(f(a))$ is typically larger than $s(a)$.

\paragraph{Computation.} We implemented the general version in Python, using exact factorisation of $f(q^e)$ for the local factors. It was checked against direct computation for $X\le 2\cdot10^4$ for $(f,k)=(\sigma,2),(\sigma,3),(\sigma,4),(\varphi,2)$, and the lists coincide. \Cref{tab:general} gives counts.

\begin{table}[ht]
\centering
\caption{Counts of $n\le10^j$ with $f(n)$ a $k$-th power.}
\label{tab:general}
\begin{tabular}{rrrrr}
\toprule
$j$ & $\sigma$, $k=2$ & $\sigma$, $k=3$ & $\sigma$, $k=4$ & $\varphi$, $k=2$\\
\midrule
1 & 2 & 2 & 1 & 5 \\
2 & 7 & 2 & 1 & 18 \\
3 & 45 & 12 & 10 & 85 \\
4 & 270 & 50 & 21 & 401 \\
5 & 1\,377 & 227 & 69 & 1\,890 \\
6 & 6\,871 & 957 & 273 & 9\,060 \\
7 & 33\,626 & 3\,972 & 1\,156 & 43\,549 \\
8 & 163\,181 & 16\,111 & 3\,898 & 207\,407 \\
9 & 789\,996 & 64\,721 & 14\,853 & 987\,438 \\
10 & 3\,805\,374 & 266\,461 & 53\,669 & 4\,686\,595 \\
\bottomrule
\end{tabular}
\end{table}

\section{Discussion}\label{sec:discussion}

\paragraph{What is proved and what is observed.} The correctness of the algorithm (\cref{thm:correct}), the bound on the size of the tree (\cref{prop:nodes}), the lower bound $X^{1-o(1)}$ for the size of the tree (\cref{prop:lower}), the bound on the search over $t$ (\cref{prop:tstage}) and the total running time (\cref{cor:time}) are proved, and so is the safety of the pruning (\cref{lem:prune}). The counts of \cref{tab:counts} and the timings are measurements. The exponents $0.73$ for time and $0.68$ for the number of solutions describe the range $10^{9}$ to $10^{14}$ only.

\paragraph{Limitations.} The first limitation is that the saving is subpolynomial. The tree has $X^{1-o(1)}$ nodes, so for large enough $X$ the algorithm is slower than any $X^{\beta}$ with $\beta<1$; the saving of the tree over $X$ is at least $\exp(\sqrt{\frac12\log X})$ and at most $X^{o(1)}$, and we do not know its exact order. The second limitation is the form of the bound for the search over $t$: \cref{prop:tstage} has the constant $\frac12$ in the exponent, where the node bound has $\sqrt{1/2}$, and the proof uses only $s(a)\ge1$. \Cref{tab:productive} shows that about half of the nodes with $a>\sqrt X$ do enter stage~1, so a proof that $T(X)=O(|\cN(X)|)$ would need a different argument. The measured ratio of the number of values in stage~1 to the number of nodes stays between $2.3$ and $3.2$ over the computed range for the plain version; this is an observation, not a theorem. The third limitation concerns the pruning: it is proved safe, but we have no bound on how many nodes it removes, and the measurements show that it removes a constant fraction only.

\paragraph{The sieve for comparison.} The speed-ups in \cref{tab:compare} are against a plain segmented sieve in C on one core. A well tuned sieve would narrow the gap by a small factor. The algorithm of this paper can also be parallelised: the subtrees below the children of the root are independent.

\paragraph{Why the method works.} The factor of $X/a$ that one pays in a sieve for the largest prime factor of $n$ is replaced by a factor $\sqrt{X/(as)}$, or by a lookup, and this uses nothing but \cref{lem:sf-square}. The same device applies to any multiplicative function for which the value at a new large prime $p$ is a polynomial in $p$ of low degree. For example for $f(n)=\sigma(n)\varphi(n)$ the condition $f(ap)$ square becomes $(p+1)(p-1)=p^2-1$ in a fixed class modulo squares, which is a Pell-type condition rather than a parametrisation by $t$; we did not pursue this.

\paragraph{Further questions.}
\begin{enumerate}[label=(\arabic*),nosep]
\item Is there an algorithm with running time $O(X^{\beta})$ for some $\beta<1$ that lists all $\sigma$-squares up to $X$? The tree of this paper has $X^{1-o(1)}$ nodes, so it would have to avoid enumerating most cofactors $a$ with $\gpf(a)$ small.
\item Can the nodes with small $\gpf(a)$ be handled by a meet-in-the-middle argument on the squarefree parts $s(a)$, so that two smooth numbers $a_1,a_2$ with $s(a_1)=s(a_2)$ are matched through a hash table?
\item What is the order of growth of $C(X)$? The data show a local exponent drifting from $0.70$ to $0.68$.
\item Can $T(X)=O(|\cN(X)|)$ be proved? Can the productive fraction in \cref{tab:productive} be estimated?
\item Is there a necessary condition for a solution in the subtree of $c$ that prunes more than the size of $s(c)$, for example one based on the primes dividing $s(c)$? Each prime $r\mid s(c)$ must divide $\sigma(q^e)$ for some $q^e\,\|\,m$.
\end{enumerate}

\section{Conclusion}\label{sec:conclusion}

We gave an algorithm that lists all $n\le X$ with $\sigma(n)$ a perfect square without evaluating $\sigma$ on all of them. It is based on the decomposition $n=ap^e$ and on the fact that, for $e=1$, the primes $p$ that complete a given cofactor $a$ are exactly the primes with $\sfp(p+1)=s(a)$. We proved correctness, a bound of $O(X\exp(-\sqrt{\log X/2}))$ for the number of cofactors that must be visited, and a bound of $O(X\exp(-\frac12\sqrt{\log X})(\log X+P(X)))$ for the total running time, with $P(X)$ the cost of a deterministic primality test, and showed separately that the number of nodes is $X^{1-o(1)}$, so the saving of the tree is subpolynomial; the two bounds do not determine its exact order. A C implementation counts the $1\,979\,846\,639$ solutions up to $10^{14}$ in 14 minutes on one core and is about $400$ times faster than a segmented sieve at $10^{10}$. The method extends to $\varphi$ and to higher powers.

\paragraph{Data and code availability.}
The source code and supplementary data are available at
\url{https://github.com/marik-11/sigma_square}.

\appendix

\section{Squarefree part of a number with no small factors}\label{app:sqfree}

The local factors $g(q,e)=\sfp(\sigma(q^e))$ for $e\ge2$ are computed with the following routine, which factors only up to the cube root.

\begin{lemma}\label{lem:cuberoot}
Let $m\ge1$ and let $p_1<p_2<\cdots$ be the primes in increasing order. Divide $m$ successively by $p_1,p_2,\dots$ (each as often as it divides), and stop at the first $p_j$ with $p_j^3>m'$, where $m'$ is the current cofactor. Let $r$ be the cofactor at the stop. Then $r$ is $1$, a prime, a square of a prime, or a product of two distinct primes, and
\[
\sfp(m)=\Bigl(\prod_{\,i<j:\ v_{p_i}(m)\ \mathrm{odd}}p_i\Bigr)\cdot\begin{cases}1&\text{if } r \text{ is a perfect square},\\ r&\text{otherwise.}\end{cases}
\]
\end{lemma}

\begin{proof}
All prime factors of $r$ are at least $p_j$, because the smaller primes have been divided out completely. If $r$ had three prime factors, counted with multiplicity, then $r\ge p_j^3>r$, a contradiction. So $r\in\{1\}\cup\{\text{prime},\ p^2,\ pq\}$. The squarefree part of $m$ is the product of the squarefree parts of the already removed prime powers and of $r$, since these are pairwise coprime (\cref{lem:sf-mult}). The squarefree part of $r$ is $1$ if $r$ is a perfect square ($r=1$ or $r=p^2$) and $r$ otherwise ($r$ prime or $pq$ with $p\ne q$).
\end{proof}

In the algorithm $m=\sigma(q^e)=(q^{e+1}-1)/(q-1)\le q^e\cdot q/(q-1)\le2q^e\le2X$, so the prime list has to contain the primes up to $(2X)^{1/3}$; if the list is exhausted before the stopping condition occurs, the cofactor satisfies the conclusion of the lemma anyway since $r\le 2X<p^3$ for the first prime $p$ beyond the list.

\begin{algorithm}
\caption{Squarefree part by trial division to the cube root}
\label{alg:sqfree}
\begin{algorithmic}[1]
\Require integer $m\ge1$; list of primes $p_1<p_2<\dots$
\Ensure $\sfp(m)$
\State $res\gets1$
\For{each prime $p$ in the list}
    \If{$p^3>m$}\ \textbf{break}\EndIf
    \If{$p\mid m$}
        \State $e\gets0$
        \While{$p\mid m$}\ $m\gets m/p$,\ $e\gets e+1$\EndWhile
        \If{$e$ is odd}\ $res\gets res\cdot p$\EndIf
    \EndIf
\EndFor
\If{$m>1$ and $m$ is not a perfect square}\ $res\gets res\cdot m$\EndIf
\State \Return $res$
\end{algorithmic}
\end{algorithm}

\begin{algorithm}
\caption{Table of squarefree parts up to $M$}
\label{alg:sftable}
\begin{algorithmic}[1]
\Require integer $M\ge1$
\Ensure array $sf[m]=\sfp(m)$ for $1\le m\le M$
\State $sf[m]\gets m$ for all $1\le m\le M$
\For{each prime $r\le\sqrt M$}
    \State $w\gets r^2$
    \While{$w\le M$}
        \For{each multiple $m$ of $w$ up to $M$}\ $sf[m]\gets sf[m]/r^2$\EndFor
        \State $w\gets w\cdot r^2$
    \EndWhile
\EndFor
\end{algorithmic}
\end{algorithm}

The second routine is correct because an integer $m$ divisible by $r^{2j}$ but not by $r^{2j+2}$ is divided by $r^2$ exactly $j$ times, which leaves $r^{v_r(m)-2j}$ with $v_r(m)-2j\in\{0,1\}$.

\section{The solutions up to 1000}\label{app:first}

The $45$ integers $n\le1000$ with $\sigma(n)$ a perfect square are
\begin{center}
\begin{tabular}{@{}*{9}{r}@{}}
1 & 3 & 22 & 66 & 70 & 81 & 94 & 115 & 119\\
170 & 210 & 214 & 217 & 265 & 282 & 310 & 322 & 343\\
345 & 357 & 364 & 382 & 385 & 400 & 472 & 497 & 510\\
517 & 527 & 642 & 651 & 679 & 710 & 742 & 745 & 782\\
795 & 820 & 862 & 884 & 889 & 930 & 935 & 966 & 970\\
\end{tabular}
\end{center}
The complete lists up to $10^{8}$ are in the repository.

\section{Reproducing the computations}\label{app:repro}

The repository \url{https://github.com/marik-11/sigma_square} contains the following files.
\begin{itemize}[nosep]
\item \code{sigma_square.c}: the algorithm of \cref{alg:main}; prints $X$, the number of solutions, the number of nodes visited and the number of elements and values in stage~1. It is compiled with \code{gcc -O2 -o sigma_square sigma_square.c -lm} and run as \code{./sigma_square 1e13}.
\item \code{sigma_square_plain.c}: the plain version used in the comparisons of \cref{sec:results}.
\item \code{sigma_square.py}: the Python implementation and the NumPy segmented sieve used in the checks.
\item \code{sigma_sieve.c}: the segmented sieve in C used for the timings of \cref{tab:compare}.
\item \code{power_values.py}: the general version of \cref{sec:general} for $f\in\{\sigma,\varphi\}$ and arbitrary $k$.
\end{itemize}
The peak memory of the C program at $X=10^{10}$ is $11$ MB; it grows like $\sqrt X$.


\end{document}